\documentclass[11pt,twoside]{amsart}
\usepackage[a4paper,inner=3.0cm,outer=2.5cm,top=2.8cm,bottom=2.8cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz-cd}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[pagebackref]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{aliascnt}
\usepackage[protrusion=true,expansion=false]{microtype}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
 urlcolor=blue!55!black,pdfauthor={Niels Feld},
 pdftitle={Gersten injectivity and Morel's purity conjecture}}

\renewcommand*{\backrefalt}[4]{%
  \ifcase #1\relax
  \or {\footnotesize\textup{[p.~#2]}}%
  \else {\footnotesize\textup{[pp.~#2]}}%
  \fi}

\newtheorem{theorem}{Theorem}[section]
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{corollaryD}{Corollary D}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\newaliascnt{conjecture}{theorem}
\newtheorem{conjecture}[conjecture]{Conjecture}
\aliascntresetthe{conjecture}
\newaliascnt{question}{theorem}
\newtheorem{question}[question]{Question}
\aliascntresetthe{question}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{question}{Question}{Questions}
\crefname{remark}{Remark}{Remarks}
\crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}

\newcommand{\A}{\mathbb{A}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Sph}{\mathbb{S}}
\newcommand{\Sm}{\mathrm{Sm}}
\newcommand{\Nis}{\mathrm{Nis}}
\newcommand{\Zar}{\mathrm{Zar}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Spc}{\mathcal{S}}
\newcommand{\PSh}{\mathrm{PSh}}
\newcommand{\SH}{\mathrm{SH}}
\newcommand{\pih}{\underline{\pi}}
\newcommand{\Pure}{\mathcal{P}}
\newcommand{\Nbh}{\mathrm{Nbh}}
\newcommand{\gen}{\mathrm{gen}}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator*{\colim}{colim}
\newcommand{\Lmot}{L_{\mathrm{mot}}}
\newcommand{\stackstag}[1]{%
  \href{https://stacks.math.columbia.edu/tag/#1}{\textup{Tag~#1}}}
\newcommand{\kerodontag}[1]{%
  \href{https://kerodon.net/tag/#1}{\textup{Tag~#1}}}
\newcommand{\arxivhtml}[2]{%
  \href{https://arxiv.org/html/#1}{#2}}
\newcommand{\arfivhtml}[2]{%
  \href{https://ar5iv.labs.arxiv.org/html/#1}{#2}}
\newcommand{\FC}[1]{\arxivhtml{2608.05005v2}{#1}}
\newcommand{\arxivabsref}[2]{%
  \href{https://arxiv.org/abs/#1}{#2}}

\numberwithin{equation}{section}
\setlist[enumerate,1]{label=\textup{(\roman*)},leftmargin=*,itemsep=3pt}
\title[Gersten injectivity and Morel's purity conjecture]
{Gersten injectivity and Morel's purity conjecture}
\author[Niels Feld]{Niels Feld$^{*}$}
\thanks{$^{*}$See the AI disclosure in \cref{sec:ai}.}
\address{IRMAR, University of Rennes, 263 Avenue G\'en\'eral Leclerc,
35000 Rennes, France}
\email{\href{mailto:niels.feld@univ-rennes.fr}{niels.feld@univ-rennes.fr}}
\urladdr{\url{https://nielsfeld.wixsite.com/website}}
\date{31 October 2026}

\begin{document}

\begin{abstract}
Morel conjectured that the $\A^1$-homotopy sheaves of an $S^1$-spectrum
built from suspension spectra of smooth projective schemes are pure; one
condition in purity is injectivity of restriction to dense open
subschemes. Over a regular base $S$, we show that this injectivity
condition, for the homotopy sheaves of algebraic $K$-theory with
coefficients in an arbitrary spectrum, is equivalent to Gersten
injectivity at the henselizations of all local rings of smooth
$S$-schemes; and that these $K$-theory spectra are pure in Morel's sense.
Hence every henselian regular local ring at which Gersten injectivity
fails, integrally, rationally, or with finite coefficients, gives a
counterexample to Morel's conjecture. The author's finite-coefficient
counterexample over $\Z_3[[x,y]]/(3+x^2-y^3)$ therefore disproves the
conjecture, already over the regular scheme
$\Spec\Z[1/2][x,y]/(3+x^2-y^3)$. Recently announced integral and rational Gersten counterexamples,
including unpublished work of the author, would show, if confirmed and
if they persist after henselization, that the conjecture fails already
for the $K$-theory spectrum itself.
\end{abstract}

\maketitle
\tableofcontents

\section{Introduction}
\label{sec:introduction}

\subsection*{Morel's conjectures over a base}
Let $S$ be a separated noetherian scheme of finite Krull dimension, and
let $\Sm_S$ be the category of smooth separated $S$-schemes of finite
type. In \cite{Morel}, Morel developed the stable $\A^1$-homotopy theory
of $S^1$-spectra on $\Sm_S$. Over a field he proved the stable
$\A^1$-connectivity theorem \cite[Theorem~6.1.8, p.~45]{Morel}. Over a
general base he formulated two conjectures.

The first, the stable $\A^1$-connectivity conjecture
\cite[Conjecture~2, p.~1]{Morel}, predicts that $\A^1$-localization
preserves connective $S^1$-spectra when $S$ is regular. Ayoub disproved
it over bases of dimension at least two \cite{Ayoub06}; see also
\cite[footnote~1, p.~1]{Morel}. A shifted form, in which connectivity
may drop by $\dim S$, was formulated by Schmidt and Strunk
\cite{SchmidtStrunk} and proved in increasing generality by
Schmidt--Strunk, Deshmukh--Hogadi--Kulkarni--Yadav \cite{DHKY} and
Druzhinin \cite{DruzhininConnectivity}; an unstable refinement is due to
Bouis and Kundu \cite{BouisKunduConnectivity}.

The second conjecture concerns purity
\cite[Conjecture~6.4.12, p.~59]{Morel}. A Nisnevich sheaf of abelian
groups on $\Sm_S$ is \emph{pure} if Zariski and Nisnevich cohomology
agree on smooth $S$-schemes and if cohomology does not change, in a
range of degrees, when one removes a closed subset of high codimension
(\cref{def:pure-sheaf}). An $S^1$-spectrum is \emph{pure} if it lies in
the smallest triangulated subcategory of the stable $\A^1$-homotopy
category containing the suspension spectra of smooth \emph{projective}
$S$-schemes and closed under arbitrary coproducts and retracts
(\cref{def:pure-spectrum}). Morel conjectured that the $\A^1$-homotopy
sheaves of pure $S^1$-spectra are pure (\cref{conj:morel}).

Morel showed that pure sheaves satisfy the Gersten conjecture at local
rings of smooth $S$-schemes \cite[Corollary~6.4.15 and
Remark~6.4.16, pp.~61--62]{Morel}. Using the Grassmannian model of
algebraic $K$-theory \cite{MV}, he observed that his two conjectures
would imply Gersten's conjecture for algebraic $K$-theory of regular
local rings \cite[pp.~7 and~62]{Morel}, and he expected the Nisnevich
sheaves associated to Quillen's $K$-groups to be pure over a regular base
\cite[Remark~6.4.13, p.~60]{Morel}.

\subsection*{Results}
For a scheme $X$ write $K(X)$ for the nonconnective algebraic $K$-theory
spectrum of perfect complexes \cite{TT,BGT}. For a spectrum $M$ put
$K(X;M)=K(X)\wedge M$ and $K_n(X;M)=\pi_nK(X;M)$. The cases of interest
are $M=\Sph$ (integral $K$-theory), $M=\Sph/N$ (coefficients $\Z/N$),
and $M=H\Q$, for which $K_n(X;H\Q)=K_n(X)\otimes\Q$. When $S$ is regular,
$X\mapsto K(X;M)$ defines an $S^1$-spectrum $K_S\wedge M$ over $S$
(\cref{sec:k-theory}). For $X\in\Sm_S$ and $x\in X$, write
$\mathcal O^h_{X,x}$ for the henselization of the local ring
$\mathcal O_{X,x}$.

\begin{theoremA}[\cref{thm:k-pure}]
Let $S$ be regular. For every spectrum $M$, the $S^1$-spectrum
$K_S\wedge M$ is pure.
\end{theoremA}

For the integral spectrum $K_S$ this is the argument indicated by Morel
\cite[Remark~6.4.13]{Morel}, based on the Grassmannian model of
algebraic $K$-theory \cite[\S4, Theorem~3.13]{MV}, \cite{ST}. We give
the details. The infinite loop spaces $\Omega^\infty\Sigma^rK$ are
reconstructed from finite products of Grassmannians by Čech nerves and
geometric realizations; no explicit model of the $E_\infty$-structure is
needed. Arbitrary coefficients then follow formally, because the pure
spectra are closed under colimits.

The second result identifies one of the conditions in purity with
Gersten injectivity. It holds for any presheaf of abelian groups, and is
proved by comparing stalks at points of the Nisnevich site
(\cref{sec:stalks}).

\begin{theoremB}[\cref{prop:characterization,thm:criterion}]
Let $S$ be regular, let $M$ be a spectrum, and let $n\in\Z$. The
following are equivalent:
\begin{enumerate}
\item for every $X\in\Sm_S$ and every dense open $U\subseteq X$, the
restriction map
$\pih_n^{\A^1}(K_S\wedge M)(X)\to\pih_n^{\A^1}(K_S\wedge M)(U)$ is
injective;
\item for every $X\in\Sm_S$ and every $x\in X$, the map
$K_n(\mathcal O^h_{X,x};M)\to K_n(\Frac\mathcal O^h_{X,x};M)$ is
injective.
\end{enumerate}
Condition~\textup{(i)} is the case $d=1$, $q=0$ of condition~(ii) in
Morel's definition of pure sheaves.
\end{theoremB}

\begin{theoremC}[\cref{thm:criterion}]
Let $S$ be regular. If Morel's \cref{conj:morel} holds over $S$, then
for every spectrum $M$, every $n\in\Z$, every $X\in\Sm_S$ and every
$x\in X$, the map
\[
 K_n(\mathcal O^h_{X,x};M)\longrightarrow K_n(\Frac\mathcal O^h_{X,x};M)
\]
is injective. In particular, if $R$ is a regular local ring whose
henselization fails Gersten injectivity integrally, rationally, or with
coefficients $\Z/N$ in some degree, then \cref{conj:morel} fails over
$\Spec R$.
\end{theoremC}

The second sentence follows from the first with $X=S=\Spec R$ and $x$
the closed point. If $R$ is henselian, the failure can be made explicit:
restriction from $S$ to any dense open on which a Gersten kernel class
vanishes is not injective (\cref{cor:henselian-base}).

\begin{corollaryD}[\cref{thm:main}]
Let $V$ be a complete discrete valuation ring of mixed characteristic
$(0,3)$ with uniformizer $3$, for instance $V=\Z_3$, and put
$A=V[[x,y]]/(3+x^2-y^3)$, $S=\Spec A$, $U=\Spec A[1/y]$. Then $K_S/3$ is
pure, and $\pih_2^{\A^1}(K_S/3)(S)\to\pih_2^{\A^1}(K_S/3)(U)$ is not
injective. Hence \cref{conj:morel} fails over the regular local scheme
$S$.
\end{corollaryD}

The arithmetic input is the author's construction of a nonzero class in
$K_2(A;\Z/3)$ supported on the divisor $V(y)$
\cite[\FC{Theorem~1.1 and Proposition~4.3}]{FeldCounterexample}. Since
this class is defined before completion, the conjecture also fails over
the regular affine scheme $\Spec\Z[1/2][x,y]/(3+x^2-y^3)$, of finite type
over $\Z$ (\cref{cor:finite-type}).

\subsection*{Integral and rational coefficients}
Preprints of OpenAI announce counterexamples to the integral Gersten
conjecture for two-dimensional ramified regular local rings of mixed
characteristic $(0,5)$, in degrees five and three
\cite{OAIGersten5,OAIGersten3}. A preprint prepared with ChatGPT/Codex
and posted by the GitHub user HayamaKazuma announces infinite-order
rational Gersten kernel classes, including for complete regular local
rings \cite{HKRational}. Independently, in work prepared with GPT-6 Astra
and not yet published, the author has obtained a rational counterexample
of Adams weight three over the three-dimensional regular local ring
\[
 N_0=\bigl(\Z_{(3)}[x,u,v]/(uv-x^2-3)\bigr)_{(x,u,v)},
\]
and has shown that it persists after henselization and completion
\cite{FeldRational,FeldRationalAdditions}. The substitution
$x\mapsto u$, $y\mapsto-v$, $z\mapsto x$ identifies $N_0$ with the ring
$\bigl(\Z_{(3)}[x,y,z]/(3+xy+z^2)\bigr)_{(x,y,z)}$ of
\cite[Theorem~2.1]{HKRational}. None of these texts has been refereed,
and the present paper does not use them as proved results; Theorem~C
shows what they would imply for Morel's conjecture.

The rings $A$ in \cite{OAIGersten5,OAIGersten3} are localizations of
finitely generated algebras, not henselian. By Theorem~B, the
codimension-one purity condition for $K_{\Spec A}$ fails if and only if
Gersten injectivity fails at the henselization of some local ring of a
smooth $\Spec A$-scheme; whether the announced classes survive
henselization is not addressed in those texts (\cref{rem:zariski}). By
contrast, \cite[Theorem~2.1]{HKRational} and
\cite{FeldRational,FeldRationalAdditions} both assert that the generic
kernel of $K_3(-)\otimes\Q$ is nonzero for the henselization and the
completion of $N_0$. If this holds, \cref{conj:morel} fails for the
integral spectrum $K_S$ and for $K_S\wedge H\Q$, over $\Spec N_0$, over
its henselization and over its completion (\cref{cor:conditional}). This
would also contradict Morel's expectation that the sheaves associated to
Quillen's $K$-groups are pure.

\subsection*{The proof and its dependencies}
\begin{enumerate}
\item Theorem~A uses the Grassmannian model of $K$-theory
\cite{MV,ST}, Nisnevich descent and homotopy invariance for regular
schemes \cite{TT,Quillen}, and formal properties of colimits. It does not
use the stable $\A^1$-connectivity conjecture, which fails in general
\cite{Ayoub06}: all connectivity statements are applied objectwise,
before motivic localization.
\item Theorem~B uses only the description of points of the Nisnevich
site by henselizations, and the continuity of $K$-theory.
\item Corollary~D uses, in addition, the nonvanishing theorem of
\cite{FeldCounterexample}.
\end{enumerate}

\subsection*{Relation to previous work}
Over a field, every strictly $\A^1$-invariant sheaf is pure
\cite[Lemma~6.4.11, p.~59]{Morel}; the proof uses Gabber's presentation
lemma \cite{Gabber94} in the form of Colliot-Th\'el\`ene--Hoobler--Kahn
\cite{CTHK}. Over a general base, Morel pointed out that strictly
$\A^1$-invariant sheaves need not be pure, for instance the pushforward
$i_*\Z$ along a closed immersion of positive codimension
\cite[pp.~6--7 and~59]{Morel}, and stressed that the generators of pure
spectra must be smooth and \emph{projective}. Deshmukh, Kulkarni and
Yadav used Ayoub's construction to produce, over the regular base
$\mathbf P^3_k$, an $\A^1$-local $S^1$-spectrum whose Nisnevich Gersten
complex is not exact \cite[\arxivhtml{2005.04674v4}{Example~3.8 and Remark~3.9}]{DKY}; that
spectrum is supported on a singular surface and is not known to be pure.
We are not aware of a previously published counterexample to
\cref{conj:morel}; see \cref{rem:novelty}.

Gersten injectivity with finite coefficients is known for discrete
valuation rings \cite{Gillet86,GeisserLevine}, for regular local rings
containing a field \cite{Quillen,Panin}, for unramified regular local
rings \cite[\arxivhtml{1710.00303v1}{Corollary~5.7}]{Skalit}, and, for coefficients invertible in
the ring, for noetherian henselian regular local rings
\cite[\arxivhtml{2608.18789v1}{Corollary~6.13}]{FeldFinite}.
By Theorem~B, the last result shows that the injectivity condition holds
for $K_S\wedge\Sph/N$ when $N$ is invertible on $S$
(\cref{rem:invertible}).

\subsection*{Organization}
\Cref{sec:definitions} fixes conventions and recalls Morel's
definitions. \Cref{sec:stalks} studies stalks of Nisnevich sheaves and
proves the characterization behind Theorem~B. \Cref{sec:k-theory} proves
Theorem~A. \Cref{sec:criterion} proves Theorems~B and~C.
\Cref{sec:example} proves Corollary~D, and \cref{sec:integral} discusses
integral and rational coefficients. \Cref{sec:remarks} contains
complements and questions.

\subsection*{Acknowledgments}
The author is grateful to Fr\'ed\'eric D\'eglise for introducing him to
the Gersten conjecture in January 2018 and for many subsequent
discussions around this problem.

\section{Conventions and Morel's definitions}
\label{sec:definitions}

\subsection{Sites and \texorpdfstring{$\infty$}{infinity}-categories}
Throughout, $S$ is a separated noetherian scheme of finite Krull
dimension, and $\Sm_S$ is the category of smooth separated $S$-schemes
of finite type, as in \cite[p.~8]{Morel}. The identity $S\to S$ is an
object of $\Sm_S$; no finiteness assumption is made on $S$ over
$\Spec\Z$. A family of étale morphisms $\{V_i\to X\}$ in $\Sm_S$ is a
\emph{Nisnevich covering} if every point $x\in X$ has a preimage in some
$V_i$ with the same residue field. For a presheaf of sets or abelian
groups $F$ on $\Sm_S$, we write $F^\#$ for its associated Nisnevich
sheaf and $\theta\colon F\to F^\#$ for the canonical map; we use the
construction $F^\#=F^{++}$ of \cite[Section~\stackstag{00W1}]{Stacks}.

We write $\Spc$ for the $\infty$-category of spaces and $\Sp$ for the
stable $\infty$-category of spectra \cite{HTT,HA}, and
$\PSh(\Sm_S,\Spc)$, $\PSh(\Sm_S,\Sp)$ for the $\infty$-categories of
presheaves of spaces and of spectra on $\Sm_S$. Limits and colimits in
these $\infty$-categories are computed objectwise.

\subsection{The stable \texorpdfstring{$\A^1$}{A1}-homotopy category of
\texorpdfstring{$S^1$}{S1}-spectra}

\begin{definition}
\label{def:motivic}
A presheaf $E\in\PSh(\Sm_S,\Sp)$ is \emph{motivic} if:
\begin{enumerate}
\item (Brown--Gersten property) $E(\varnothing)\simeq 0$, and for every
distinguished Nisnevich square
\[
\begin{tikzcd}
 W\arrow[r]\arrow[d] & Y\arrow[d,"p"]\\
 U\arrow[r,"j"] & X
\end{tikzcd}
\]
in $\Sm_S$, that is, a cartesian square with $j$ an open immersion, $p$
étale, and $p$ inducing an isomorphism
$p^{-1}(X\setminus U)_{\mathrm{red}}\to(X\setminus U)_{\mathrm{red}}$,
the square of spectra obtained by applying $E$ is cartesian
\cite[Definition~3.1.6, p.~20]{Morel}, \cite[\S3, Definition~1.3]{MV};
\item ($\A^1$-invariance) for every $X\in\Sm_S$, the projection induces
an equivalence $E(X)\to E(X\times\A^1)$.
\end{enumerate}
Let $\SH^{S^1}(S)\subseteq\PSh(\Sm_S,\Sp)$ be the full subcategory of
motivic presheaves. Motivic presheaves of spaces are defined in the same
way, with $0$ replaced by the point.
\end{definition}

\begin{lemma}
\label{lem:motivic-closed}
The full subcategory $\SH^{S^1}(S)$ of $\PSh(\Sm_S,\Sp)$ is closed under
small limits and small colimits. It is a stable accessible localization;
we write $\Lmot$ for its left adjoint.
\end{lemma}
\begin{proof}
Both conditions in \cref{def:motivic} ask that certain squares of
spectra be cartesian and certain maps be equivalences. Limits of
cartesian squares are cartesian. In the stable $\infty$-category $\Sp$ a
square is cartesian if and only if it is cocartesian
\cite[Proposition~1.1.3.4]{HA}, and colimits of cocartesian squares are
cocartesian. Limits and colimits of equivalences are equivalences.
Since limits and colimits in $\PSh(\Sm_S,\Sp)$ are computed objectwise,
both conditions are preserved. The subcategory is defined by locality
with respect to a set of maps, namely the maps representing the two
conditions, so it is an accessible localization \cite[\S5.5.4]{HTT}.
\end{proof}

The homotopy category of $\SH^{S^1}(S)$ is Morel's stable
$\A^1$-homotopy category $\SH^{S^1}_{\A^1}(\Sm_S)$ \cite[\S4]{Morel}: by
\cite[Remark~3.1.8, Lemma~4.1.4 and Remark~4.2.6]{Morel}, for every
presheaf of spectra $E$ with the two properties of \cref{def:motivic}
and every $X\in\Sm_S$, the map $E(X)\to L_{\A^1}(a_{\Nis}E)(X)$ to the
$\A^1$-localization of the associated sheaf of spectra is a stable weak
equivalence. Under this identification, cofiber sequences in
$\SH^{S^1}(S)$ are Morel's exact triangles and coproducts are his
wedges. For a presheaf of spaces $Y$ we write
$\Sigma^\infty_+Y=\Lmot\Sigma^\infty_+Y\in\SH^{S^1}(S)$, and for
$X\in\Sm_S$ we write $\Sigma^\infty_+X$ for the case of the represented
presheaf.

\begin{definition}[{\cite[Definition~4.2.2, p.~30]{Morel}}]
\label{def:homotopy-sheaf}
Let $E\in\SH^{S^1}(S)$ and $n\in\Z$. The $n$-th $\A^1$-homotopy sheaf
$\pih_n^{\A^1}(E)$ is the Nisnevich sheaf associated to the presheaf
of abelian groups $X\mapsto\pi_nE(X)$. For arbitrary
$E\in\PSh(\Sm_S,\Sp)$ put $\pih_n^{\A^1}(E)=\pih_n^{\A^1}(\Lmot E)$.
\end{definition}

In particular, if $E$ is motivic, then $\pih_n^{\A^1}(E)$ is the sheaf
associated to $X\mapsto\pi_nE(X)$; in Morel's model this is
\cite[Remark~4.2.6, p.~31]{Morel}.

\subsection{Pure sheaves and pure spectra}

\begin{definition}[{\cite[Definition~6.4.9, p.~59]{Morel}}]
\label{def:pure-sheaf}
A Nisnevich sheaf of abelian groups $\mathcal F$ on $\Sm_S$ is \emph{pure} if:
\begin{enumerate}
\item for every $X\in\Sm_S$ and every $q\geq0$, the map
$H^q_{\Zar}(X;\mathcal F)\to H^q_{\Nis}(X;\mathcal F)$ is an isomorphism;
\item for every $X\in\Sm_S$, every integer $d\geq0$ and every open
subscheme $U\subseteq X$ whose complement is everywhere of codimension
at least $d$, the map $H^q_{\Nis}(X;\mathcal F)\to H^q_{\Nis}(U;\mathcal F)$ is an
isomorphism for $q\leq d-2$ and injective for $q=d-1$.
\end{enumerate}
\end{definition}

We only use the case $d=1$, $q=0$ of condition~(ii). An open subscheme
$U\subseteq X$ has complement of codimension at least one everywhere if
and only if $U$ contains every generic point of $X$, that is, if and
only if $U$ is dense. So this case reads:
\begin{equation}
\label{eq:injectivity}
 \text{for every } X\in\Sm_S \text{ and every dense open }
 U\subseteq X,\ \text{the map } \mathcal F(X)\to\mathcal F(U)\text{ is injective.}
\end{equation}

\begin{definition}[{\cite[p.~59 and footnote~14]{Morel}}]
\label{def:pure-spectrum}
Let $\Pure(S)\subseteq\SH^{S^1}(S)$ be the smallest full subcategory
which contains $\Sigma^\infty_+X$ for every smooth projective
$S$-scheme $X$ and is closed under equivalences, cofibers, the shifts
$\Sigma^{\pm1}$, retracts and arbitrary coproducts. Its objects are
called \emph{pure}.
\end{definition}

Morel calls the corresponding subcategory of the homotopy category the
thick triangulated subcategory generated by the suspension spectra of
smooth projective $S$-schemes; his footnote~14 \cite[p.~59]{Morel}
specifies closure under arbitrary wedges, retracts, cones and
suspensions. Since shifts and cofibers in $\SH^{S^1}(S)$ induce those of
its homotopy category, \cref{def:pure-spectrum} defines the same class
of objects.

\begin{conjecture}[{Morel, \cite[Conjecture~6.4.12, p.~59]{Morel}}]
\label{conj:morel}
For every pure $S^1$-spectrum $E$ over $S$ and every $n\in\Z$, the sheaf
$\pih_n^{\A^1}(E)$ is pure.
\end{conjecture}

The conjecture is stated under the standing hypotheses above, without
a regularity assumption; Morel's discussion of its consequences concerns
regular bases, and all our bases are regular.

\begin{lemma}
\label{lem:pure-colimits}
The full subcategory $\Pure(S)$ is closed under all small colimits in
$\SH^{S^1}(S)$.
\end{lemma}
\begin{proof}
In a stable $\infty$-category the pushout $B\sqcup_AC$ is the cofiber of
the map $A\to B\oplus C$ whose components are the first given map and
the negative of the second \cite[Proposition~1.1.3.4]{HA}; it lies in
$\Pure(S)$ when $A$, $B$, $C$ do. Hence $\Pure(S)$ admits small
coproducts and pushouts, computed in $\SH^{S^1}(S)$. By
\cite[Proposition~4.4.2.6]{HTT} it admits all small colimits, and by
\cite[Proposition~4.4.2.7]{HTT} the inclusion, which preserves
coproducts and pushouts, preserves all small colimits.
\end{proof}

\section{Stalks at points of the Nisnevich site}
\label{sec:stalks}

In this section $S$ is in addition normal. Every $X\in\Sm_S$ is then
normal \cite[\stackstag{033C}]{Stacks}, and a connected affine
$X\in\Sm_S$ is integral, since a noetherian normal ring is a finite
product of normal domains \cite[\stackstag{030C}]{Stacks}.

\subsection{Nisnevich neighbourhoods}

\begin{definition}
\label{def:nbh}
Let $X\in\Sm_S$ and $x\in X$. A \emph{Nisnevich neighbourhood} of $x$ is
a pair $(V,v)$ where $V$ is a connected affine scheme with an étale
morphism $V\to X$, and $v\in V$ is a point mapping to $x$ with
$\kappa(v)=\kappa(x)$. A morphism $(V',v')\to(V,v)$ is an $X$-morphism
$V'\to V$ sending $v'$ to $v$. We write $\Nbh(X,x)$ for this category.
For a presheaf $F$ of abelian groups on $\Sm_S$ put
\[
 F_x=\colim_{(V,v)\in\Nbh(X,x)^{\mathrm{op}}}F(V),\qquad
 F^\gen_x=\colim_{(V,v)\in\Nbh(X,x)^{\mathrm{op}}}\
 \colim_{W\subseteq V\text{ dense open}}F(W),
\]
and let $F_x\to F^\gen_x$ be induced by restriction.
\end{definition}

\begin{lemma}
\label{lem:nbh}
Let $X\in\Sm_S$ and $x\in X$.
\begin{enumerate}
\item The category $\Nbh(X,x)$ is nonempty, has at most one morphism
between any two objects, and any two objects receive morphisms from a
common object. Hence the colimits in \cref{def:nbh} are filtered.
\item Every object $(V,v)$ of $\Nbh(X,x)$ has $V$ integral, and every
morphism $(V',v')\to(V,v)$ induces an injection
$\mathcal O(V)\to\mathcal O(V')$.
\item The ring $\colim_{(V,v)}\mathcal O(V)$ is the henselization
$\mathcal O^h_{X,x}$ of $\mathcal O_{X,x}$; it is a domain, and
$\Frac\mathcal O^h_{X,x}=\colim_{(V,v)}\Frac\mathcal O(V)$.
\item If $X$ is affine and connected, $x$ is a closed point and
$\mathcal O(X)$ is a henselian local ring, then $(X,x)$ is an initial
object of $\Nbh(X,x)$. Hence $F_x=F(X)$ for every presheaf $F$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Since $X$ is locally noetherian, $x$ has a connected affine open
neighbourhood, which is an object. Let $a,b\colon V'\to V$ be two
morphisms $(V',v')\to(V,v)$. The étale morphism $V\to X$ is unramified,
so its diagonal is an open immersion \cite[\stackstag{02GE}]{Stacks}; it
is also a closed immersion since $V$ is affine and $X$ is separated.
The locus where $a$ and $b$ agree is the preimage of the diagonal under
$(a,b)\colon V'\to V\times_XV$, hence open and closed in $V'$. It
contains $v'$: the points of $V\times_XV$ lying over $v$ under both
projections correspond to the prime ideals of
$\kappa(v)\otimes_{\kappa(x)}\kappa(v)=\kappa(x)$, so there is exactly
one such point, the diagonal point $\Delta(v)$. Since
$a(v')=b(v')=v$, the point $(a,b)(v')$ is of this kind, so it lies on
the diagonal. As $V'$ is connected, $a=b$. Given $(V_1,v_1)$ and
$(V_2,v_2)$, the point $(v_1,v_2)$ of $V_1\times_XV_2$ has residue field
$\kappa(x)$; a connected affine open neighbourhood of it in the étale
$X$-scheme $V_1\times_XV_2$ is a common source.

(ii) The scheme $V$ is connected, affine, and étale, hence smooth, over
the normal scheme $X$; so it is normal \cite[\stackstag{033C}]{Stacks}
and, being connected, integral. An étale morphism $V'\to V$ is
open, so it maps the generic point of $V'$ to that of $V$. A dominant
morphism of integral affine schemes induces an injection on rings.

(iii) The henselization $\mathcal O^h_{X,x}$ is the colimit of
$\mathcal O(U)$ over the étale neighbourhoods $(U,u)$ of $(X,x)$ with
$\kappa(u)=\kappa(x)$ \cite[\stackstag{04HY}]{Stacks}; compare
\cite[Example~5.1.3, p.~36]{Morel}. Every such neighbourhood contains a
connected affine open neighbourhood of $u$, which is an object of
$\Nbh(X,x)$, so these objects are cofinal and the colimit may be
computed over $\Nbh(X,x)$. By (ii) it is a filtered colimit of domains along
injective maps, hence a domain. Every fraction $f/g$ with $g\neq0$ has
numerator and denominator in a common $\mathcal O(V)$, which gives the
formula for the fraction field.

(iv) Let $(V,v)$ be an object. Choose an affine open
$\Spec B\subseteq V$ containing $v$. The étale ring map
$\mathcal O(X)\to B$ and the prime of $v$, which lies over the maximal
ideal with the same residue field, admit a section $B\to\mathcal O(X)$
because $\mathcal O(X)$ is henselian
\cite[\stackstag{04GG}, item~(8)]{Stacks}. This gives a morphism
$(X,x)\to(V,v)$, unique by (i).
\end{proof}

\begin{lemma}
\label{lem:generic}
Let $V\in\Sm_S$ be integral with generic point $\eta$, and let
$g\colon W'\to V$ be an étale morphism with $W'$ integral and a point
$w\in W'$ such that $g(w)=\eta$ and $\kappa(w)=\kappa(\eta)$. Then there
are dense opens $W_1\subseteq W'$ and $W_2\subseteq V$ such that $g$
restricts to an isomorphism $W_1\to W_2$.
\end{lemma}
\begin{proof}
Since $g$ is flat with discrete fibers,
$\dim\mathcal O_{W',w}=\dim\mathcal O_{V,\eta}=0$
\cite[\stackstag{00ON}]{Stacks}, so $w$ is a generic point of the
integral scheme $W'$, namely its unique one. The local rings at the generic points
are $\kappa(w)$ and $\kappa(\eta)$, and $g$ induces an isomorphism
between them. Thus $g$ is a birational morphism of integral schemes,
locally of finite type, with reduced target. The conclusion is
\cite[\stackstag{0BAC}]{Stacks}.
\end{proof}

\begin{remark}
\label{rem:generic-stalk}
\Cref{lem:generic} shows that the dense open subschemes of an integral
$V\in\Sm_S$ are cofinal among the Nisnevich neighbourhoods of its
generic point $\eta$. Thus $\colim_{W}F(W)$, over dense opens
$W\subseteq V$, is the stalk $F_\eta$, and $F^\gen_x$ is the colimit of
the stalks of $F$ at the generic points of the neighbourhoods of $x$.
\end{remark}

\subsection{Local vanishing and stalks of sheafifications}

\begin{lemma}
\label{lem:local}
Let $F$ be a presheaf of abelian groups on $\Sm_S$ and $Y\in\Sm_S$.
\begin{enumerate}
\item For $s\in F(Y)$, one has $\theta(s)=0$ in $F^\#(Y)$ if and only if
there is a Nisnevich covering $\{Y_j\to Y\}$ with $s|_{Y_j}=0$ for all
$j$.
\item For $\alpha\in F^\#(Y)$ there are a Nisnevich covering
$\{Y_j\to Y\}$ and $s_j\in F(Y_j)$ with $\alpha|_{Y_j}=\theta(s_j)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $\theta=\theta_2\circ\theta_1$ with $\theta_1\colon F\to F^+$ and
$\theta_2\colon F^+\to F^{++}$. The presheaf $F^+$ is separated, so
$\theta_2$ is injective \cite[\stackstag{00WB}]{Stacks}. Thus $\theta(s)=0$ if and only
if $\theta_1(s)=0$. By construction $F^+(Y)$ is the filtered colimit of
the zeroth Čech groups $H^0(\mathcal U,F)$ over coverings $\mathcal U$
of $Y$, and the image of $s$ in $H^0(\mathcal U,F)$ is the family of its
restrictions; this proves (i). Part (ii) is
\cite[\stackstag{00WK}]{Stacks}.
\end{proof}

\begin{lemma}
\label{lem:stalk-sheafification}
Let $F$ be a presheaf of abelian groups on $\Sm_S$, let $X\in\Sm_S$ and
$x\in X$. The map $F_x\to(F^\#)_x$ induced by $\theta$ is bijective.
\end{lemma}
\begin{proof}
Injectivity: if $s\in F(V)$ satisfies $\theta(s)|_{V}=0$ for some
neighbourhood $(V,v)$, then by \cref{lem:local}(i) there is a covering
$\{V_j\to V\}$ with $s|_{V_j}=0$; some $V_j$ has a point $v_j$ over $v$
with $\kappa(v_j)=\kappa(x)$, and a connected affine open neighbourhood
$V''$ of $v_j$ in $V_j$ gives a neighbourhood $(V'',v_j)\to(V,v)$ with
$s|_{V''}=0$. Surjectivity: for $\alpha\in F^\#(V)$, by
\cref{lem:local}(ii) there are a covering $\{V_j\to V\}$ and
$s_j\in F(V_j)$ with $\alpha|_{V_j}=\theta(s_j)$; choosing $j$ and $V''$
as before, the image of $\alpha$ in $(F^\#)_x$ is the image of
$s_j|_{V''}$.
\end{proof}

\subsection{The characterization}

\begin{proposition}
\label{prop:characterization}
Let $S$ be normal and let $F$ be a presheaf of abelian groups on
$\Sm_S$. The following are equivalent:
\begin{enumerate}
\item for every $X\in\Sm_S$ and every dense open $U\subseteq X$, the map
$F^\#(X)\to F^\#(U)$ is injective;
\item for every $X\in\Sm_S$ and every $x\in X$, the map
$F_x\to F^\gen_x$ is injective.
\end{enumerate}
\end{proposition}
\begin{proof}
(i)$\Rightarrow$(ii). Let $\xi\in F_x$ map to zero in $F^\gen_x$.
Represent $\xi$ by $s\in F(V)$ for a neighbourhood $(V,v)$. Since the
colimit defining $F^\gen_x$ is filtered (\cref{lem:nbh}(i)), after
replacing $(V,v)$ by a neighbourhood mapping to it we may assume that
$s|_W=0$ for a dense open $W\subseteq V$. Then $\theta(s)\in F^\#(V)$
restricts to $\theta(s|_W)=0$ in $F^\#(W)$, so $\theta(s)=0$ by~(i).
Hence the image of $\xi$ in $(F^\#)_x$ vanishes, and $\xi=0$ by
\cref{lem:stalk-sheafification}.

(ii)$\Rightarrow$(i). Let $\alpha\in F^\#(X)$ with $\alpha|_U=0$. Fix
$x\in X$. By \cref{lem:local}(ii), and choosing a point over $x$ with
the same residue field as in the proof of
\cref{lem:stalk-sheafification}, there are a neighbourhood $(V,v)$ of
$x$ and $s\in F(V)$ with $\alpha|_V=\theta(s)$. Let $\eta$ be the
generic point of the integral scheme $V$ (\cref{lem:nbh}(ii)). The
étale morphism $V\to X$ is open, so it maps $\eta$ to a generic point of
$X$, which lies in $U$; hence $W=V\times_XU$ is a dense open of $V$.
Since $\theta(s|_W)=\alpha|_W=0$, \cref{lem:local}(i) gives a covering
$\{W_j\to W\}$ with $s|_{W_j}=0$. Some $W_j$ contains a point $w$ over
$\eta$ with $\kappa(w)=\kappa(\eta)$; let $W'$ be a connected affine
open neighbourhood of $w$ in $W_j$, which is integral. By
\cref{lem:generic}, there are dense opens $W_1\subseteq W'$ and
$W_2\subseteq V$ with an isomorphism $W_1\to W_2$ over $V$. Pulling back
$s|_{W_2}$ along it gives $s|_{W_1}=0$, so $s|_{W_2}=0$. Thus the image
of $s$ in $F^\gen_x$ vanishes, and by~(ii) its image in $F_x$ vanishes:
there is a neighbourhood $(V_x,v_x)\to(V,v)$ with $s|_{V_x}=0$, hence
$\alpha|_{V_x}=0$.

The family $\{V_x\to X\}_{x\in X}$ is a Nisnevich covering of $X$, and
$\alpha$ restricts to zero on each member. Since $F^\#$ is a sheaf,
$\alpha=0$.
\end{proof}

\begin{corollary}
\label{cor:henselian-sections}
Let $S=\Spec R$ with $R$ a normal henselian noetherian local ring of
finite Krull dimension, and let $F$ be a presheaf of abelian groups on
$\Sm_S$. Then $\theta\colon F(S)\to F^\#(S)$ is bijective.
\end{corollary}
\begin{proof}
Let $s$ be the closed point. By \cref{lem:nbh}(iv), $F_s=F(S)$ and
$(F^\#)_s=F^\#(S)$. Apply \cref{lem:stalk-sheafification}.
\end{proof}

\begin{remark}
\Cref{cor:henselian-sections} expresses that $\Spec R$ is a point of the
Nisnevich topos when $R$ is henselian; compare
\cite[Example~5.2.8, p.~41]{Morel}.
\Cref{prop:characterization} concerns only the case $d=1$, $q=0$ of
condition~(ii) in \cref{def:pure-sheaf}, and uses henselian local rings.
It may be compared with Morel's equivalence between purity and the
Gersten conjecture \cite[Corollary~6.4.15 and Remark~6.4.16]{Morel},
which uses condition~(i) of \cref{def:pure-sheaf}, that is
\cite[Definition~6.4.9(1)]{Morel}, to pass to Zariski local rings.
\end{remark}

\section{Algebraic \texorpdfstring{$K$}{K}-theory spectra are pure}
\label{sec:k-theory}

In this section $S$ is in addition regular.

\subsection{The \texorpdfstring{$K$}{K}-theory presheaves}

\begin{lemma}
\label{lem:k-motivic}
Let $S$ be regular and let $M$ be a spectrum. The presheaf
$X\mapsto K(X;M)$ on $\Sm_S$ is motivic, and $K(X)$ is connective for
every $X\in\Sm_S$. The functor $M\mapsto(X\mapsto K(X;M))$ from $\Sp$
to $\SH^{S^1}(S)$ preserves small colimits and shifts.
\end{lemma}
\begin{proof}
Every $X\in\Sm_S$ is smooth over the regular scheme $S$, hence regular
\cite[\stackstag{07NF}]{Stacks}; it is also noetherian, separated and
of finite Krull dimension. For such $X$ the negative $K$-groups vanish
\cite[Proposition~6.8]{TT}, so $K(X)$ is connective. Moreover $K(X)$
agrees with the $K$-theory $G(X)$ of coherent sheaves
\cite[Theorem~3.21]{TT}, \cite[Chapter~V, Theorem~3.4]{Weibel}, and
$G(X)\to G(X\times\A^1)$ is an equivalence by Quillen's homotopy
theorem for flat morphisms whose fibres are affine spaces
\cite[\S7, Proposition~4.1]{Quillen}. This proves
$\A^1$-invariance. The Brown--Gersten property is Nisnevich descent for
$K$-theory of perfect complexes \cite[Theorem~10.8]{TT}; also
$K(\varnothing)=0$.

Smashing with $M$ is an exact functor on $\Sp$, so it preserves
cartesian squares and equivalences; hence $X\mapsto K(X;M)$ is motivic.
Smashing with $K(X)$ preserves colimits and shifts in $M$. Colimits in
$\SH^{S^1}(S)$ are computed objectwise by \cref{lem:motivic-closed},
which proves the last assertion.
\end{proof}

We write $K_S\wedge M\in\SH^{S^1}(S)$ for this presheaf, $K_S$ for
$K_S\wedge\Sph$, and $K_S/N$ for $K_S\wedge\Sph/N$, the cofiber of
multiplication by $N$ on $K_S$.

\subsection{Recollections on spectra and spaces}
For a spectrum $E$ and $r\geq0$ put $Y_r(E)=\Omega^\infty\Sigma^rE$,
pointed by the base point. The equivalence $Y_r(E)\simeq\Omega
Y_{r+1}(E)$ is adjoint to a map $\Sigma Y_r(E)\to Y_{r+1}(E)$, which
induces maps
\begin{equation}
\label{eq:transition}
 \Sigma^{-r}\Sigma^\infty Y_r(E)\longrightarrow
 \Sigma^{-r-1}\Sigma^\infty Y_{r+1}(E)
\end{equation}
compatible with the maps
$\varepsilon_r\colon\Sigma^{-r}\Sigma^\infty Y_r(E)\to E$ obtained by
desuspending the counits $\Sigma^\infty\Omega^\infty\Sigma^rE\to
\Sigma^rE$.

\begin{lemma}
\label{lem:stabilization}
Let $E$ be a connective spectrum. The maps $\varepsilon_r$ induce an
equivalence
$\colim_{r\geq0}\Sigma^{-r}\Sigma^\infty Y_r(E)\xrightarrow{\sim}E$,
natural in $E$, where the colimit is taken along \eqref{eq:transition}.
\end{lemma}
\begin{proof}
Fix $r\geq1$. Since $E$ is connective, $Y_r(E)$ is $(r-1)$-connected.
For an $(r-1)$-connected pointed CW complex $Y$ and $k\geq0$, the
suspension $\pi_j(\Sigma^kY)\to\pi_{j+1}(\Sigma^{k+1}Y)$ is an
isomorphism for $j\leq2(r-1+k)$ by the Freudenthal suspension theorem
\cite[Corollary~4.24]{Hatcher}, since $\Sigma^kY$ is
$(r-1+k)$-connected. Passing to the colimit over $k$, the unit
$\eta\colon Y\to\Omega^\infty\Sigma^\infty Y$ is an isomorphism on
$\pi_j$ for $0\leq j\leq2r-2$.

Take $Y=Y_r(E)$. The triangle identity
$\Omega^\infty(\varepsilon)\circ\eta_{\Omega^\infty\Sigma^rE}=\mathrm{id}$
shows that $\Omega^\infty$ of the counit $\Sigma^\infty Y_r(E)\to
\Sigma^rE$ is an isomorphism on $\pi_j$ for $0\leq j\leq2r-2$, hence so
is the counit itself. For $j<0$ both sides have vanishing $\pi_j$. Thus
$\pi_n(\Sigma^{-r}\Sigma^\infty Y_r(E))\to\pi_nE$ is an isomorphism
whenever $r\geq n+2$. Homotopy groups of spectra commute with
sequential colimits, which proves the claim; naturality follows from
naturality of the counits.
\end{proof}

\begin{lemma}
\label{lem:sp-generated}
Let $\mathcal C\subseteq\Sp$ be a full subcategory containing the sphere
$\Sph$ and closed under equivalences, small colimits and $\Sigma^{-1}$.
Then $\mathcal C=\Sp$.
\end{lemma}
\begin{proof}
Every space $Y$ is the colimit of the constant diagram with value the
point indexed by $Y$ itself \cite[\S3.3.4]{HTT}; since
$\Sigma^\infty_+$ preserves colimits, $\Sigma^\infty_+Y\in\mathcal C$.
For pointed $Y$, the reduced suspension spectrum
$\Sigma^\infty Y=\mathrm{cofib}(\Sigma^\infty_+\ast\to\Sigma^\infty_+Y)$
lies in $\mathcal C$. By \cref{lem:stabilization}, every connective
spectrum lies in $\mathcal C$. An arbitrary spectrum $E$ is the
sequential colimit of its connective covers
$\tau_{\geq-k}E=\Sigma^{-k}\tau_{\geq0}(\Sigma^kE)$, $k\geq0$, as one
checks on homotopy groups; hence $E\in\mathcal C$.
\end{proof}

\begin{lemma}
\label{lem:cech}
Let $\mathcal X$ be an $\infty$-topos, for instance
$\PSh(\Sm_S,\Spc)$, let $Y\in\mathcal X$ be pointed, and assume that
$*\to Y$ is an effective epimorphism. Let $\check C_\bullet$ be its Čech
nerve, $\check C_p=*\times_Y\cdots\times_Y*$ with $p+1$ factors. Then:
\begin{enumerate}
\item $\check C_p\simeq(\Omega Y)^p$ for $p\geq0$, where
$\Omega Y=*\times_Y*$;
\item the map $\colim_{\Delta^{\mathrm{op}}}\check C_\bullet\to Y$ is an
equivalence;
\item for every $q\geq0$, the map
$\colim_{[p]\in\Delta^{\mathrm{op}}}\check C_p^{\,q}\to Y^q$ is an
equivalence.
\end{enumerate}
In $\PSh(\Sm_S,\Spc)$, the map $*\to Y$ is an effective epimorphism if
$Y(X)$ is connected for every $X\in\Sm_S$.
\end{lemma}
\begin{proof}
(i) Induction on $p$, the case $p=0$ being $\check C_0=*$. For $p\geq1$,
$\check C_p\simeq\check C_{p-1}\times_Y*$, and $\check C_{p-1}\to Y$
factors through $*\to Y$; pasting cartesian squares gives
$\check C_p\simeq\check C_{p-1}\times(*\times_Y*)$.

(ii) This is the definition of an effective epimorphism
\cite[\S6.2.3]{HTT}.

(iii) The diagonal $\Delta^{\mathrm{op}}\to(\Delta^{\mathrm{op}})^q$ is
cofinal because $\Delta^{\mathrm{op}}$ is sifted
\cite[Definition~5.5.8.1 and Lemma~5.5.8.4]{HTT}. In an $\infty$-topos,
finite products commute with colimits in each variable, since colimits
are universal \cite[Theorem~6.1.0.6]{HTT}. Hence
$Y^q\simeq\colim_{(\Delta^{\mathrm{op}})^q}\check C_{p_1}\times\cdots
\times\check C_{p_q}\simeq\colim_{[p]\in\Delta^{\mathrm{op}}}\check
C_p^{\,q}$.

For the last assertion: limits and colimits in $\PSh(\Sm_S,\Spc)$ are
objectwise, so a map is an effective epimorphism if it is so
objectwise, and a map of spaces is an effective epimorphism if and only
if it is surjective on $\pi_0$ \cite[\S7.2.1]{HTT}.
\end{proof}

\subsection{The Grassmannian model}
For $n\geq0$, the Grassmannian $\Gr_n(\mathcal O_S^{2n})$ of rank-$n$
subbundles of $\mathcal O_S^{2n}$ which are locally direct summands is
smooth and projective over $S$. For $n=0$ it is $S$. For $n\geq1$,
taking the quotient by the
subbundle identifies it with the Grassmannian of rank-$n$ locally free
quotients of $\mathcal O_S^{2n}$, which is represented by the base change
to $S$ of a scheme over $\Spec\Z$ \cite[\stackstag{089T} and
\stackstag{089U}]{Stacks}. Over $\Spec\Z$ this scheme is smooth and
proper, and the Plücker map is a closed embedding into a projective
space \cite[\S1, Construction of Grassmannian]{Nitsure}. Following \cite[\S4]{MV} and
\cite[\arfivhtml{1309.5818}{\S1}]{ST}, let $\Gr=\colim_{n\geq0}\Gr_n(\mathcal O_S^{2n})$ be
the infinite Grassmannian, the colimit in presheaves of sets on $\Sm_S$
along the standard closed immersions. We regard $\Gr$ and the constant
presheaf $\Z$ as presheaves of spaces.

\begin{theorem}[Morel--Voevodsky; Schlichting--Tripathi]
\label{thm:grassmannian}
Let $S$ be regular. There is a morphism $\Z\times\Gr\to\Omega^\infty K$
in $\PSh(\Sm_S,\Spc)$ whose motivic localization is an equivalence.
\end{theorem}
\begin{proof}
This is \cite[\S4, Theorem~3.13, p.~140]{MV}. Schlichting and Tripathi
gave a corrected proof of the step relating $\Z\times BGL$ to
$K$-theory \cite[\arfivhtml{1309.5818}{introduction, Theorem~8.2 and Remark~8.5}]{ST}. The
presheaf $\Omega^\infty K$ is motivic, since $\Omega^\infty$ preserves
limits and $K$ is motivic (\cref{lem:k-motivic}); thus the statement in
the unstable $\A^1$-homotopy category of \cite{MV} is equivalent to the
displayed one. In \cite{MV}, $\Z$ denotes the constant Nisnevich sheaf;
the constant presheaf maps to it by a Zariski-local equivalence, which
motivic localization inverts.
\end{proof}

\begin{lemma}
\label{lem:products}
Let $f\colon A\to B$ be a morphism in $\PSh(\Sm_S,\Spc)$ whose motivic
localization is an equivalence. Then for every $q\geq0$ the motivic
localization of $f^q\colon A^q\to B^q$ is an equivalence.
\end{lemma}
\begin{proof}
It suffices to treat $f\times\mathrm{id}_C$ for a presheaf $C$, since
$f^q$ is a composite of such maps. Let $Z$ be a motivic presheaf of
spaces, and let $Z^C$ be the internal mapping object, so that
$\mathrm{Map}(D\times C,Z)\simeq\mathrm{Map}(D,Z^C)$. Writing $C$ as a
colimit of representable presheaves $h_T$ gives $Z^C\simeq\lim_TZ^{h_T}$
with $Z^{h_T}(X)=Z(X\times_ST)$. The functor $X\mapsto X\times_ST$
preserves distinguished squares and commutes with $-\times\A^1$, so each
$Z^{h_T}$ is motivic, and so is the limit $Z^C$. Hence
$\mathrm{Map}(B\times C,Z)\to\mathrm{Map}(A\times C,Z)$ is identified
with $\mathrm{Map}(B,Z^C)\to\mathrm{Map}(A,Z^C)$, an equivalence.
\end{proof}

\subsection{Purity}
The functor $Y\mapsto\Sigma^\infty_+Y=\Lmot\Sigma^\infty_+Y$ from
$\PSh(\Sm_S,\Spc)$ to $\SH^{S^1}(S)$ preserves small colimits, being a
composite of left adjoints. It inverts morphisms whose motivic
localization is an equivalence, because its right adjoint
$\Omega^\infty$ takes values in motivic presheaves of spaces. If $Y$ is
pointed, its reduced suspension spectrum $\Sigma^\infty Y$ is the cofiber
of $\Sigma^\infty_+(*)\to\Sigma^\infty_+Y$, where $*$ is the terminal
presheaf, represented by $S$.

\begin{definition}
\label{def:good}
A presheaf $Y\in\PSh(\Sm_S,\Spc)$ is \emph{pure-generated} if
$\Sigma^\infty_+(Y^q)\in\Pure(S)$ for every $q\geq0$.
\end{definition}

For $q=0$ the condition says that $\Sigma^\infty_+S$ is pure, which
holds because $S\to S$ is smooth and projective.

\begin{lemma}
\label{lem:good-grassmannian}
Let $S$ be regular. The presheaf $\Omega^\infty K$ is pure-generated.
\end{lemma}
\begin{proof}
By \cref{thm:grassmannian,lem:products},
$\Sigma^\infty_+((\Omega^\infty K)^q)\simeq
\Sigma^\infty_+((\Z\times\Gr)^q)$. In presheaves of sets, filtered
colimits commute with finite products, so
$(\Z\times\Gr)^q\simeq\coprod_{\Z^q}\colim_n\Gr_n(\mathcal
O_S^{2n})^q$, with $q$-fold fiber products over $S$. This colimit of
presheaves of sets is also the colimit in presheaves of spaces:
colimits are objectwise, and a sequential colimit of sets computed in
$\Spc$ is discrete, since filtered colimits of $0$-truncated spaces are
$0$-truncated \cite[\kerodontag{0631}]{Kerodon}. Each
$\Gr_n(\mathcal O_S^{2n})^q$ is smooth and projective over $S$, as a
fiber product of smooth projective $S$-schemes. So
$\Sigma^\infty_+((\Z\times\Gr)^q)$ is a coproduct of sequential
colimits of pure objects, hence pure by \cref{lem:pure-colimits}.
\end{proof}

\begin{lemma}
\label{lem:good-induction}
Let $Y$ be a pointed presheaf of spaces with $Y(X)$ connected for every
$X\in\Sm_S$. If $\Omega Y$ is pure-generated, then so is $Y$.
\end{lemma}
\begin{proof}
By \cref{lem:cech},
$Y^q\simeq\colim_{[p]\in\Delta^{\mathrm{op}}}(\Omega Y)^{pq}$ for
every $q\geq0$. Since $\Sigma^\infty_+$ preserves colimits,
$\Sigma^\infty_+(Y^q)$ is a geometric realization of the pure objects
$\Sigma^\infty_+((\Omega Y)^{pq})$; apply \cref{lem:pure-colimits}.
\end{proof}

\begin{theorem}
\label{thm:k-pure}
Let $S$ be a separated regular noetherian scheme of finite Krull
dimension. For every spectrum $M$, the $S^1$-spectrum $K_S\wedge M$ is
pure. In particular $K_S$, $K_S/N$ for $N\geq1$, and $K_S\wedge H\Q$
are pure.
\end{theorem}
\begin{proof}
\emph{The case $M=\Sph$.} For $r\geq0$ let $Y_r$ be the pointed
presheaf $X\mapsto\Omega^\infty\Sigma^rK(X)$. Then $Y_0=\Omega^\infty
K$, $\Omega Y_{r+1}\simeq Y_r$, and $Y_{r+1}(X)$ is connected because
$\pi_0Y_{r+1}(X)=K_{-r-1}(X)=0$ (\cref{lem:k-motivic}). By
\cref{lem:good-grassmannian} and induction using
\cref{lem:good-induction}, every $Y_r$ is pure-generated; in particular
$\Sigma^\infty_+Y_r$ and its cofiber $\Sigma^\infty Y_r$ are pure. Since
each $K(X)$ is connective, \cref{lem:stabilization} applied objectwise
gives an equivalence
$\colim_r\Sigma^{-r}\Sigma^\infty Y_r\xrightarrow{\sim}K$ in
$\PSh(\Sm_S,\Sp)$, with objectwise suspension spectra. Applying
$\Lmot$, which preserves colimits and shifts and fixes the motivic
presheaf $K$, gives $K_S\simeq\colim_r\Sigma^{-r}\Sigma^\infty Y_r$ in
$\SH^{S^1}(S)$. By \cref{lem:pure-colimits}, $K_S$ is pure.

\emph{General $M$.} Let $\mathcal C\subseteq\Sp$ be the full
subcategory of spectra $M$ with $K_S\wedge M\in\Pure(S)$. It contains
$\Sph$ by the first case, and is closed under small colimits and
$\Sigma^{-1}$ by \cref{lem:k-motivic,lem:pure-colimits}. By
\cref{lem:sp-generated}, $\mathcal C=\Sp$.
\end{proof}

\begin{remark}
\label{rem:k-pure-scope}
The proof uses the $E_\infty$-structure of $K$-theory only through the
deloopings $\Omega^\infty\Sigma^rK$, which are part of the spectrum;
Čech nerves replace bar constructions. The same argument applies to any
motivic presheaf of spectra $E$ such that $E(X)$ is connective for every
$X\in\Sm_S$ and $\Omega^\infty E$ is motivically equivalent to a filtered
colimit of smooth projective $S$-schemes, compatibly with finite
products. Connectivity of the homotopy sheaves of $E$ would not suffice:
the Čech nerve argument needs each $\Omega^\infty\Sigma^{r+1}E(X)$ to be
connected. Morel suggests that orthogonal Grassmannians play this role
for Hermitian $K$-theory \cite[Remark~6.4.13]{Morel}; the finite stages of
the orthogonal Grassmannians of Schlichting and Tripathi are smooth and
affine \cite[\arfivhtml{1309.5818}{Lemma~2.2 and Theorem~1.1}]{ST}, so
additional input would be needed.
\end{remark}

\section{Gersten injectivity and the purity conjecture}
\label{sec:criterion}

\begin{lemma}
\label{lem:k-stalks}
Let $S$ be regular, $M$ a spectrum, $n\in\Z$, and let $F$ be the
presheaf $X\mapsto K_n(X;M)$ on $\Sm_S$. For $X\in\Sm_S$ and $x\in X$,
the map $F_x\to F^\gen_x$ of \cref{def:nbh} is identified with
\[
 K_n(\mathcal O^h_{X,x};M)\longrightarrow
 K_n(\Frac\mathcal O^h_{X,x};M).
\]
\end{lemma}
\begin{proof}
Nonconnective $K$-theory commutes with filtered colimits of rings
\cite[Proposition~3.20]{TT}, \cite{BGT}; so does
smashing with $M$ and taking homotopy groups. For each neighbourhood
$(V,v)$ the dense opens $D(f)$, $0\neq f\in\mathcal O(V)$, are cofinal
among dense opens of $V$, and $\colim_f\mathcal O(V)[1/f]=\Frac\mathcal
O(V)$. Hence $\colim_WF(W)=K_n(\Frac\mathcal O(V);M)$, and
\cref{lem:nbh}(iii) gives $F_x=K_n(\mathcal O^h_{X,x};M)$ and
$F^\gen_x=K_n(\Frac\mathcal O^h_{X,x};M)$, compatibly with restriction.
\end{proof}

\begin{theorem}
\label{thm:criterion}
Let $S$ be a separated regular noetherian scheme of finite Krull
dimension, $M$ a spectrum and $n\in\Z$. Put
$\mathcal M=\pih_n^{\A^1}(K_S\wedge M)$.
\begin{enumerate}
\item The sheaf $\mathcal M$ satisfies \eqref{eq:injectivity} if and only
if $K_n(\mathcal O^h_{X,x};M)\to K_n(\Frac\mathcal O^h_{X,x};M)$ is
injective for every $X\in\Sm_S$ and $x\in X$.
\item If \cref{conj:morel} holds over $S$, then the maps in~(i) are
injective for every $M$, $n$, $X$ and $x$.
\item If $R$ is a regular local ring whose henselization $R^h$ satisfies
$\ker\bigl(K_n(R^h;M)\to K_n(\Frac R^h;M)\bigr)\neq0$ for some $M$ and
$n$, then \cref{conj:morel} fails over $\Spec R$, for the pure spectrum
$K_{\Spec R}\wedge M$.
\end{enumerate}
\end{theorem}
\begin{proof}
(i) By \cref{lem:k-motivic} and \cref{def:homotopy-sheaf}, $\mathcal M$
is the sheaf associated to $X\mapsto K_n(X;M)$. A regular scheme is
normal, so \cref{prop:characterization} applies; combine it with
\cref{lem:k-stalks}.

(ii) By \cref{thm:k-pure}, $K_S\wedge M$ is pure, so \cref{conj:morel}
implies that $\mathcal M$ is pure, in particular that it satisfies
\eqref{eq:injectivity}. Apply~(i).

(iii) Apply~(ii) with $S=X=\Spec R$ and $x$ the closed point, for which
$\mathcal O^h_{X,x}=R^h$. The ring $R$ is regular, noetherian, of finite
Krull dimension, and $\Spec R$ is separated.
\end{proof}

\begin{corollary}
\label{cor:henselian-base}
Let $R$ be a regular henselian noetherian local ring, $S=\Spec R$, $M$ a
spectrum and $n\in\Z$. Let $a\in K_n(R;M)$ be nonzero, and suppose that
$a$ restricts to zero in $K_n(U;M)$ for a dense open $U\subseteq S$.
Then
$\pih_n^{\A^1}(K_S\wedge M)(S)\to\pih_n^{\A^1}(K_S\wedge M)(U)$ is not
injective; hence the pure sheaf condition \eqref{eq:injectivity} and
\cref{conj:morel} fail over $S$.
\end{corollary}
\begin{proof}
Let $\mathcal M=\pih_n^{\A^1}(K_S\wedge M)$. The square
\[
\begin{tikzcd}
 K_n(R;M)\arrow[r]\arrow[d,"\theta"'] & K_n(U;M)\arrow[d,"\theta"]\\
 \mathcal M(S)\arrow[r] & \mathcal M(U)
\end{tikzcd}
\]
commutes, and the left vertical map is bijective by
\cref{cor:henselian-sections}. So $\theta(a)\neq0$ while
$\theta(a)|_U=0$. The spectrum $K_S\wedge M$ is pure by
\cref{thm:k-pure}.
\end{proof}

\begin{remark}
\label{rem:fraction-field}
Under the hypotheses of \cref{cor:henselian-base}, a class $a$ in the
kernel of $K_n(R;M)\to K_n(\Frac R;M)$ vanishes on some principal open
$D(f)$, $f\neq0$, by continuity of $K$-theory, as in the proof of
\cref{lem:k-stalks}. So the explicit open $U$ always exists.
\end{remark}

\begin{remark}[Invertible coefficients]
\label{rem:invertible}
If $N$ is invertible on $S$, the rings $\mathcal O^h_{X,x}$ are
noetherian henselian regular local rings in which $N$ is invertible
(henselization preserves regularity \cite[\stackstag{06LN}]{Stacks}), and
$K_n(\mathcal O^h_{X,x};\Z/N)\to K_n(\Frac\mathcal O^h_{X,x};\Z/N)$ is
injective by
\cite[\arxivhtml{2608.18789v1}{Corollary~6.13}]{FeldFinite},
using primary decomposition of $\Z/N$. By \cref{thm:criterion}(i), the
sheaves $\pih_n^{\A^1}(K_S/N)$ then satisfy \eqref{eq:injectivity}. So, with
coefficients $\Z/N$, the method produces counterexamples only when $N$
is not invertible on $S$.
\end{remark}

\section{The finite-coefficient counterexample}
\label{sec:example}

Let $V$ be a complete discrete valuation ring of mixed characteristic
$(0,3)$ in which $3$ is a uniformizer, for instance $V=\Z_3$. Put
\[
 A=V[[x,y]]/(3+x^2-y^3),\qquad S=\Spec A,\qquad U=\Spec A[1/y].
\]
Fix a primitive cube root of unity $\zeta$ in an algebraic closure of
$\Frac V$, put $O=V[\zeta]$, and let $\sigma$ be the nontrivial
automorphism of $O$ over $V$.

\begin{lemma}
\label{lem:ring}
\begin{enumerate}
\item The ring $A$ is a complete, hence henselian, regular local domain
of dimension two with maximal ideal $(x,y)$.
\item The element $y$ is prime, and $x\mapsto\zeta^2-\zeta=-1-2\zeta$
induces an isomorphism of $V$-algebras $A/yA\simeq O$; the ring $O$ is a
discrete valuation ring.
\item The closed subset $V(y)$ is irreducible of codimension one, and
$U$ is dense in $S$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The ring $V[[x,y]]$ is a complete regular local ring of dimension
three with maximal ideal $\mathfrak n=(3,x,y)$, and
$f=3+x^2-y^3\equiv3\not\equiv0$ modulo $\mathfrak n^2$ since $3$ is a
uniformizer of $V$. Hence $A=V[[x,y]]/(f)$ is regular local of
dimension two \cite[\stackstag{00NQ}]{Stacks}, a domain
\cite[\stackstag{00NP}]{Stacks}, with maximal ideal $(x,y)$ generated by
a regular system of parameters. It is complete as a quotient of a
complete noetherian local ring, and complete local rings are henselian
\cite[\stackstag{04GM}]{Stacks}; compare
\cite[\FC{Theorem~1.1}]{FeldCounterexample}.

(ii) This is \cite[\FC{Lemma~4.1}]{FeldCounterexample}: one has
$(\zeta^2-\zeta)^2=-3$, so $A/yA\simeq V[[x]]/(x^2+3)\simeq O$, and
$x^2+3$ is an Eisenstein polynomial. In particular $yA$ is prime.

(iii) The prime $yA$ is nonzero and minimal over $(y)$, so it has height
one by Krull's principal ideal theorem. Thus $V(y)$ is irreducible of
codimension one in the integral scheme $S$, and $U=D(y)$ is nonempty,
hence dense.
\end{proof}

\begin{theorem}[{\cite[\FC{Theorem~1.1, equations~(7)--(8) and
Proposition~4.3}]{FeldCounterexample}}]
\label{thm:arithmetic}
Let $i\colon\Spec(A/yA)\to\Spec A$ be the closed immersion. Choose
$\beta_0\in K_2(O;\Z/3)$ whose image under the coefficient boundary
$K_2(O;\Z/3)\to K_1(O)$ is the class of $\zeta$; it exists because
$\zeta^3=1$. Put $\beta=2(\beta_0-\sigma^*\beta_0)$, regarded as a class
of $K_2(A/yA;\Z/3)$ via \cref{lem:ring}(ii). Then $a=i_*\beta\in
K_2(A;\Z/3)$ is nonzero.
\end{theorem}

In \cite{FeldCounterexample} the class is written
$\beta=\tfrac12(\beta_0-\sigma^*\beta_0)$; since $K_2(O;\Z/3)$ is killed
by $3$, multiplication by $\tfrac12$ is multiplication by $2$. The
pushforward $i_*$ is restriction of scalars on $G$-theory, and
$G_2(A;\Z/3)=K_2(A;\Z/3)$ by the resolution theorem
\cite[Chapter~V, Theorem~3.3]{Weibel}. The proof that $a\neq0$ passes to
the normal surface obtained by adjoining $\zeta$, where the supporting
divisor splits into two conjugate components and the class becomes the
product of a mod-$3$ class lifting $\zeta$ with the class of a line
bundle of order three; this product is detected in weight two of the
motivic filtration \cite[\FC{\S\S2--4}]{FeldCounterexample}.

\begin{lemma}
\label{lem:vanish-on-U}
The image of $a$ in $K_2(U;\Z/3)=K_2(A[1/y];\Z/3)$ is zero.
\end{lemma}
\begin{proof}
Quillen's localization theorem gives a fiber sequence
$G(A/yA)\xrightarrow{i_*}G(A)\to G(A[1/y])$
\cite[\S7, Proposition~3.2]{Quillen}; see also
\cite[Theorem~7.4]{TT}. Smashing with
$\Sph/3$ preserves fiber sequences, so the composite
$G_2(A/yA;\Z/3)\to G_2(A;\Z/3)\to G_2(A[1/y];\Z/3)$ is zero. The last two
groups are $K_2(A;\Z/3)$ and $K_2(A[1/y];\Z/3)$, compatibly with
restriction, by the resolution theorem
\cite[Chapter~V, Theorem~3.3]{Weibel}, since $A$ and $A[1/y]$ are
regular. This argument is contained in the proof of
\cite[\FC{Proposition~4.3}]{FeldCounterexample}.
\end{proof}

\begin{theorem}
\label{thm:main}
The $S^1$-spectrum $K_S/3$ is pure, and the restriction map
$\pih_2^{\A^1}(K_S/3)(S)\to\pih_2^{\A^1}(K_S/3)(U)$ is not injective.
Hence $\pih_2^{\A^1}(K_S/3)$ is not pure, and \cref{conj:morel} fails
over the two-dimensional regular local scheme $S$.
\end{theorem}
\begin{proof}
Apply \cref{cor:henselian-base} with $R=A$, $M=\Sph/3$, $n=2$, the dense
open $U$ of \cref{lem:ring}(iii), and the class $a$ of
\cref{thm:arithmetic}, which vanishes on $U$ by
\cref{lem:vanish-on-U}.
\end{proof}

The class of \cref{thm:arithmetic} is already defined before completion,
which gives a base of finite type over $\Z$.

\begin{corollary}
\label{cor:finite-type}
Put $f=3+x^2-y^3$,
\[
 B=\Z[1/2][x,y]/(f),\qquad
 R_0=B_{(3,x,y)}=\bigl(\Z_{(3)}[x,y]/(f)\bigr)_{(x,y)}.
\]
The ring $B$ is regular, and Gersten injectivity
$K_2(R_0^h;\Z/3)\to K_2(\Frac R_0^h;\Z/3)$ fails for the henselization
$R_0^h$ of $R_0$. Consequently \cref{conj:morel} fails, for the pure
spectrum $K/3$, over $\Spec R_0$ and over the regular affine scheme
$\Spec B$ of finite type over $\Z$.
\end{corollary}
\begin{proof}
\emph{Regularity.} The ring $P=\Z[1/2][x,y]$ is regular
\cite[\stackstag{07NF}]{Stacks}. Let $\mathfrak p\subset P$ be a prime
containing $f$, with maximal ideal $\mathfrak m$ in $P_{\mathfrak p}$,
and suppose $f\in\mathfrak m^2$. The derivations $\partial/\partial x$
and $\partial/\partial y$ of $P_{\mathfrak p}$ map $\mathfrak m^2$ into
$\mathfrak m$, so $2x,3y^2\in\mathfrak p$, hence $x\in\mathfrak p$. If
$3\notin\mathfrak p$, then $y\in\mathfrak p$ and $3=f-x^2+y^3\in
\mathfrak p$, a contradiction. So $3\in\mathfrak p$, then
$y^3=3+x^2-f\in\mathfrak p$, and $\mathfrak p=(3,x,y)$. The regular local
ring $P_{\mathfrak p}$ has dimension three and maximal ideal generated
by $3,x,y$; hence $3\notin\mathfrak m^2$, and $f\equiv3$ modulo
$\mathfrak m^2$, a contradiction. Thus $f\notin\mathfrak m^2$ for every
such $\mathfrak p$, and $B_{\mathfrak p}=P_{\mathfrak p}/(f)$ is regular
\cite[\stackstag{00NQ}]{Stacks}. Since $2$ is a unit in $\Z_{(3)}$ and
$3=y^3-x^2$ in $B$, the two descriptions of $R_0$ agree.

\emph{The class.} The ring $C_0=R_0/yR_0=\Z_{(3)}[x]/(x^2+3)$ is a
discrete valuation ring with uniformizer $x$, since $x^2+3$ is
Eisenstein. The element $\zeta_0=(-1-x)/2$ satisfies
$\zeta_0^2+\zeta_0+1=(x^2+3)/4=0$, and $\sigma_0\colon x\mapsto-x$ is an
automorphism of $C_0$ with $\sigma_0(\zeta_0)=\zeta_0^2$. As in
\cref{thm:arithmetic}, choose $b_0\in K_2(C_0;\Z/3)$ with coefficient
boundary $[\zeta_0]$, and put
$a_0=i_{0*}\bigl(2(b_0-\sigma_0^*b_0)\bigr)\in K_2(R_0;\Z/3)$, where
$i_0\colon\Spec C_0\to\Spec R_0$ and the pushforward is taken on
$G$-theory, as in \cref{thm:arithmetic}. As in
\cref{lem:vanish-on-U}, $a_0$ vanishes in $K_2(R_0[1/y];\Z/3)$.

\emph{Comparison with \cref{thm:main}.} The completion of $R_0$ is the
ring $A$ of \cref{sec:example} for $V=\Z_3$, and $R_0\to A$ is flat
\cite[\stackstag{00MC}]{Stacks}. For a finitely generated $C_0$-module
$M$ one has $M\otimes_{R_0}A=M\otimes_{C_0}A/yA$, naturally in $M$, and
these functors are exact; so the image of $a_0$ in $K_2(A;\Z/3)$ is the
pushforward of the image of $2(b_0-\sigma_0^*b_0)$ in
$K_2(A/yA;\Z/3)$. Under $A/yA\simeq O$ of \cref{lem:ring}(ii), $x$ maps
to $\zeta^2-\zeta$, so $\zeta_0\mapsto\zeta$ and $\sigma_0$ induces
$\sigma$. By naturality of the coefficient boundary, the image of $b_0$
in $K_2(O;\Z/3)$ is an admissible choice of $\beta_0$ in
\cref{thm:arithmetic}, so the image of $a_0$ in $K_2(A;\Z/3)$ is nonzero.

\emph{Conclusion.} The map $R_0\to A$ factors through $R_0^h$, because
$A$ is identified with the completion of $R_0^h$
\cite[\stackstag{06LJ}]{Stacks}. Hence the image of $a_0$ in
$K_2(R_0^h;\Z/3)$ is nonzero. Since $y\neq0$ in the domain $R_0^h$, this
image vanishes in $K_2(\Frac R_0^h;\Z/3)$. As $R_0^h$ is the
henselization of the local ring of $\Spec B$ at $(3,x,y)$, and of
$\Spec R_0$ at its closed point, \cref{thm:criterion}(ii), applied with
$X=S$, gives the assertion.
\end{proof}

\section{Integral and rational coefficients}
\label{sec:integral}

\begin{remark}[The integral sheaf in \cref{thm:main}]
\label{rem:integral}
By \cite[\FC{Theorem~1.1}]{FeldCounterexample}, $K_1(A)[3]=0$, so the
coefficient sequence identifies $K_2(A;\Z/3)$ with $K_2(A)/3$; the class
$a$ lifts to $c\in K_2(A)\setminus3K_2(A)$ whose image in
$K_2(\Frac A)$ is divisible by $3$
\cite[\FC{Corollary~5.1}]{FeldCounterexample}. On the other hand
$K_2(A)\to K_2(\Frac A)$ is injective by van der Kallen \cite{vdK76}.
By \cref{cor:henselian-sections}, $\pih_2^{\A^1}(K_S)(S)=K_2(A)$. A
section vanishing on $U$ has zero stalk at the generic point of $S$, and
by \cref{rem:generic-stalk,lem:stalk-sheafification} this stalk is the
image of the section in $K_2(\Frac A)$; so the integral sheaf
$\pih_2^{\A^1}(K_S)$ satisfies \eqref{eq:injectivity} for $U\subseteq S$.
The example therefore does not by itself contradict Morel's expectation
that the sheaves associated to Quillen's $K$-groups are pure
\cite[Remark~6.4.13]{Morel}.
\end{remark}

Integral and rational Gersten counterexamples have recently been
announced \cite{OAIGersten5,OAIGersten3,HKRational}, and the author has
obtained a rational one in unpublished work
\cite{FeldRational,FeldRationalAdditions}. We have not refereed these
texts; the following statements record what \cref{thm:criterion} would
give.

\begin{corollary}
\label{cor:conditional}
Put
\[
 N_0=\bigl(\Z_{(3)}[x,u,v]/(uv-x^2-3)\bigr)_{(x,u,v)},\qquad
 \widehat N_0=\Z_3[[x,u,v]]/(uv-x^2-3),
\]
and let $N_0^h$ be the henselization of $N_0$. Let $R$ be $N_0^h$ or
$\widehat N_0$, and assume that there is a nonzero
$a\in K_3(R)\otimes\Q$ whose image in $K_3(\Frac R)\otimes\Q$ is zero.
Then, for $M=\Sph$ and for $M=H\Q$, \cref{conj:morel} fails for the pure
spectrum $K_S\wedge M$ over $S=\Spec R$. If $R=N_0^h$, it also fails over
$S=\Spec N_0$.
\end{corollary}
\begin{proof}
The ring $N_0$ is a regular local ring of dimension three, essentially of
finite type over $\Z$: the ambient ring
$\Z_{(3)}[x,u,v]_{(3,x,u,v)}$ is regular local of dimension four, the
element $uv-x^2-3$ has nonzero image $-3$ in the cotangent space, and
the maximal ideal of the quotient is $(x,u,v)$ since $3=uv-x^2$
\cite[\stackstag{00NQ}]{Stacks}. Its henselization is a noetherian
\cite[\stackstag{06LJ}]{Stacks} henselian regular local ring
\cite[\stackstag{06LN}]{Stacks}. Its completion is $\widehat N_0$,
since completion of finite modules over a noetherian local ring is
exact; it is a regular local ring \cite[\stackstag{07NY}]{Stacks},
henselian because it is complete \cite[\stackstag{04GM}]{Stacks}.

\emph{Integral classes.} Choose $b\in K_3(R)$ and an integer $d\geq1$
with $b\otimes1=da$. The image of $b$ in $K_3(\Frac R)$ is torsion,
say of order $m\geq1$. Then $c=mb$ satisfies $c|_{\Frac R}=0$ and
$c\otimes1=mda\neq0$, so $c$ has infinite order.

\emph{Conclusion.} By \cref{rem:fraction-field}, the classes $c$ and
$a$ vanish on a dense open $D(f)\subseteq\Spec R$. Since $R$ is a
henselian regular noetherian local ring, \cref{cor:henselian-base},
applied to $c$ with $M=\Sph$ and to $a$ with $M=H\Q$ (recall that
$K_3(R;H\Q)=K_3(R)\otimes\Q$), gives the assertion over $\Spec R$. If
$R=N_0^h$, then Gersten injectivity fails at the henselization of $N_0$,
integrally and rationally, and \cref{thm:criterion}(iii) gives the
assertion over $\Spec N_0$.
\end{proof}

\begin{remark}[Sources for the hypothesis]
\label{rem:conditional-sources}
The hypothesis of \cref{cor:conditional} is asserted in two independent
texts.
\begin{enumerate}
\item By \cite[Theorem~2.1]{HKRational}, transported along the
isomorphism $x\mapsto u$, $y\mapsto-v$, $z\mapsto x$, an explicit
product of three unit symbols in $K_3(N_0)$ has infinite order in
$K_3(\widehat N_0)$ and vanishes in $K_3(N_0[1/u])$. Its image in
$K_3(N_0^h)$ then has infinite order as well, because
$N_0\to\widehat N_0$ factors through $N_0^h$.
\item In \cite{FeldRational}, a nonzero class of Adams weight three in
the generic kernel of $K_3(N_0)\otimes\Q$ is obtained by pushing a
cyclotomic weight-two class forward from the divisor $u=0$; in
\cite{FeldRationalAdditions} it is shown to remain nonzero in
$K_3(N_0^h)\otimes\Q$ and in $K_3(\widehat N_0)\otimes\Q$.
\end{enumerate}
\end{remark}

\begin{remark}[Classes over non-henselian local rings]
\label{rem:zariski}
The preprints \cite{OAIGersten5,OAIGersten3} announce nonzero kernels of
$K_n(A)\to K_n(\Frac A)$, for $n=5$ and $n=3$, where $A$ is a
two-dimensional ramified regular local ring of mixed characteristic
$(0,5)$ obtained by localizing a finitely generated algebra. By
\cref{thm:criterion}, such a class $c$ contradicts \cref{conj:morel} for
$K_{\Spec A}$ as soon as its image in $K_n(A^h)$ is nonzero. Conversely,
if Gersten injectivity holds at the henselizations of all local rings of
smooth $\Spec A$-schemes, then the injectivity condition
\eqref{eq:injectivity} holds for $\pih_n^{\A^1}(K_{\Spec A})$ by
\cref{thm:criterion}(i), even though $c\neq0$. Thus the relevant
question is whether these classes survive henselization; the cited
texts do not discuss henselization.
\end{remark}

\begin{remark}[Morel's route to the Gersten conjecture]
Morel observed that his two conjectures, applied to $K_S$, would imply
Gersten's conjecture for algebraic $K$-theory of regular local rings
\cite[p.~62]{Morel}. \Cref{thm:criterion} isolates the part of this
implication that involves only \cref{conj:morel}: its codimension-one
injectivity condition for $K_S\wedge M$ is equivalent to Gersten
injectivity at henselizations, and does not involve the stable
$\A^1$-connectivity conjecture.
\end{remark}

\section{Complements and questions}
\label{sec:remarks}

\begin{remark}[Search for prior counterexamples]
\label{rem:novelty}
For this version we searched for counterexamples to Morel's
Conjecture~6.4.12 in the work citing \cite{Morel}, in particular on
stable $\A^1$-connectivity over a base
\cite{Ayoub06,SchmidtStrunk,DHKY,DruzhininConnectivity,BouisKunduConnectivity},
on Gersten complexes over a general base \cite{DKY}, and in the recent
Gersten counterexamples \cite{FeldCounterexample,OAIGersten5,OAIGersten3,
HKRational,FeldRational,FeldRationalAdditions}, none of which mentions Morel's purity conjecture. We did
not find one. This is evidence, not a proof, of novelty.
\end{remark}

\begin{question}
\label{q:corrected}
Which modification of \cref{conj:morel} could hold over regular bases?
By \cref{thm:criterion,rem:invertible}, the codimension-one condition
for $K$-theory spectra holds with coefficients invertible on $S$.
Morel also expected purity for étale cohomology with torsion
coefficients prime to the residue characteristics
\cite[pp.~6 and~60]{Morel}. One may ask whether \cref{conj:morel}
holds for pure spectra whose homotopy sheaves are annihilated by some
positive integer invertible on $S$, such as $K_S/N$ with $N$ invertible
on $S$; the results above establish
only the codimension-one injectivity condition for these. Restricting
instead to spectra on which all residue characteristics act invertibly
would still include $K_S\wedge H\Q$, and would therefore be ruled out by
the rational counterexamples of \cref{cor:conditional} if its hypothesis
is confirmed.
\end{question}

\begin{question}
Do the integral classes of \cite{OAIGersten5,OAIGersten3} remain nonzero
in $K_n(A^h)$?
\end{question}

\section{AI disclosure}
\label{sec:ai}
An earlier version of this manuscript was drafted with OpenAI's GPT-6
Astra under the author's direction, including the deduction from the
finite-coefficient counterexample. The present version was revised with
Anthropic's Claude (Opus~5.5), which checked Morel's definitions against
\cite{Morel}, searched the literature for prior counterexamples, proposed
the characterization by henselian stalks and the extension to arbitrary
coefficients, added
references, and proofread the final text. An adversarial referee
report produced with GPT-6 Astra suggested the corrections in
\cref{rem:k-pure-scope,q:corrected} and the finite-type base of
\cref{cor:finite-type}. All suggestions were checked by the author, who assumes
full responsibility for the statements, proofs and references.

\end{document}